%% file: offset.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\definecolor{rust}{HTML}{974626}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Liouville and Möbius on a fixed Gaussian line from ratios of Hecke L-functions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\OO}{\mathbb Z[i]}
\newcommand{\ra}{\mathfrak a}
\newcommand{\rd}{\mathfrak d}
\newcommand{\rp}{\mathfrak p}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathcal E}
\newcommand{\PP}{\mathcal P}
\newcommand{\muk}{\mu_K}

\newcommand{\Ll}{\mathcal L}
\newcommand{\wt}{\widetilde}
\newcommand{\sm}{\mathcal S}

\DeclareMathOperator{\rad}{rad}

\begin{document}
\begin{center}
{\LARGE\bfseries Liouville and M\"obius on a fixed Gaussian line\\[3pt]
from ratios of Hecke $L$-functions\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $b$ be a fixed nonzero integer. We deduce cancellation
of both $\lambda(n^2+b^2)$ and $\mu(n^2+b^2)$ from the angular
Riemann hypothesis over $\Q(i)$ and a conjecture on the mean of a
single ratio of Hecke $L$-functions. Each positive integer $n$ is
counted once. A qualitative comparison of two lengths of the mean
suffices. Under the local ratios hypothesis of Gou, Wang and Xu
with any power saving we obtain
\[
  \sum_{n\le x}\lambda(n^2+b^2)
      \ll_b x\left(\frac{\log\log x}{\log x}\right)^{1/4}.
\]
This bound survives the sum of absolute imbalances over all
patterns of repeated prime factors. A wider uniform version of
Waxman's ratios conjecture gives bounds $x^{2/3+\eps}$ for
Liouville and $x^{1/2+\eps}$ for M\"obius.

The argument keeps the difference of the shifts as a variable.
On the line $n+i$ the Dirichlet coefficient at index one gives
M\"obius. Summing the coefficients at square indices gives Liouville.
We show how to recover a growing set of coefficients even when
the shifts are restricted to a small neighbourhood of each other.
The required estimates for ratios remain conjectural.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.22em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{problem}
\input{ratios}
\input{arithmetic}
\input{profiles}
\input{selector}
\input{shifts}
\input{local}
\input{separated}
\input{qualitative}
\input{groups}
\input{references}

\end{document}

%% file: problem.tex
\section{Keeping the difference of the shifts}\label{sec:problem}

How often does $n^2+1$ have an even number of prime factors,
counting multiplicity? Write $\Omega(t)$ for this number,
$\lambda(t)=(-1)^{\Omega(t)}$ and $\mu$ for the M\"obius function.
Polynomial Chowla predicts that the even and odd counts differ
by $o(x)$ for $1\le n\le x$. We will use the same ratio of
angular Hecke $L$-functions that Gou, Wang and Xu
\cite[Theorem~1.4]{GWX} use to count prime values of $n^2+1$.
The information we read from the ratio is different.

For an integer $t\ge1$ put
\[
                  f_z(t)=\sum_{m\mid t}\mu(t/m)m^{-z}.
\]
At $z=0$ this is zero unless $t=1$. Its derivative at zero
is $-\Lambda(t)$, where $\Lambda(p^j)=\log p$ for primes $p$
and $j\ge1$, with $\Lambda$ zero elsewhere.
For parity it pays to keep $z$ free. For instance $7^2+1=50$ gives
\[
                  f_z(50)=5^{-z}-10^{-z}-25^{-z}+50^{-z}.
\]
Here the coefficient of $1^{-z}$ vanishes. The square indices
contribute $-1$, which is $\lambda(50)$. In general,
\begin{equation}\label{eq:squares}
            \lambda(t)=\sum_{d^2\mid t}\mu(t/d^2).
\end{equation}
The difficulty is to distinguish the coefficients of the
\emph{average} of $f_z(n^2+1)$ when the ratios hypothesis allows
only very small $z$. Even a power saving for the average on a
small disc does not directly bound the coefficient at index one.

\subsect{Setting}
Let $K=\Q(i)$ and let $Q\ra$ denote the norm of a nonzero
integral ideal of $\OO$. The angular Hecke characters and their
$L$-functions are
\[
   \xi_k((w))=\exp(4ik\arg w),\qquad
   L_k(s)=\sum_{\ra}\xi_k(\ra)(Q\ra)^{-s}\qquad(\Re s>1),
\]
with $k$ a positive integer. Write \textup{(RH$_{\rm ang}$)}
for the assertion that these $L_k$ have no zeros in $\Re s>1/2$.
All the cancellation theorems below assume this assertion.
They also require estimates for
\begin{equation}\label{eq:ratio}
    P(Y;s,z)=\frac{1}{Y}\sum_{1\le k\le Y}\frac{L_k(s+z)}{L_k(s)}
                \qquad(Y>0).
\end{equation}
Section~\ref{sec:ratios} specifies the conjectural inputs in full.
We use positive integers in sums over $n$, real cutoffs and natural
logarithms. Throughout, $b\in\Z\setminus\{0\}$ is fixed and
$P_b(n)=n^2+b^2$.

\begin{thm}[Local shifts]\label{th:local}
Assume \textup{(RH$_{\rm ang}$)} and Hypothesis~1.3 of
Gou, Wang and Xu \cite{GWX} for any fixed $\omega_H>0$ in its
stated range. Then
\begin{align}
  \sum_{n\le x}\lambda(P_b(n))
     &\ll_b x(\log\log x/\log x)^{1/4},\label{eq:liou}\\
  \sum_{n\le x}\mu(P_b(n))
     &\ll_{b,\eps} x(\log x)^{-1/2+\eps}.\label{eq:mob}
\end{align}
For $|b|=1$ the bound in \eqref{eq:mob} improves to
$x\exp(-c\sqrt{\log x})$ for some $c>0$.
The conclusions already follow under \textup{(RH$_{\rm ang}$)}
and condition \textup{(L)} of Section~\ref{sec:ratios}.
\end{thm}

Constants in conditional statements may depend on the assumed
bounds. Condition (L) compares the means at lengths $Y$ and $2Y$,
integrating over a fixed interval of \emph{real} positive $z$.
We next give the conclusions from a qualitative input and from
a wider range of heights.

\begin{thm}[Two lengths]\label{th:qual}
Assume \textup{(RH$_{\rm ang}$)} and Hypothesis~2.5 of \cite{GWX},
or just \textup{(RH$_{\rm ang}$)} and condition \textup{(D)}
of Section~\ref{sec:ratios}. Then
\[
                 \sum_{n\le x}g(P_b(n))=o_b(x)
                       \qquad(g=\lambda,\mu).
\]
\end{thm}

\begin{thm}[Separated heights]\label{th:wide}
Assume \textup{(RH$_{\rm ang}$)} and the uniform form \textup{(W)}
of the two-term ratios prediction of Waxman \cite{Wax}.
For every $\eps>0$,
\begin{equation}\label{eq:wide}
 \sum_{n\le x}\lambda(P_b(n))\ll_{b,\eps} x^{2/3+\eps},
 \qquad
 \sum_{n\le x}\mu(P_b(n))\ll_{b,\eps} x^{1/2+\eps}.
\end{equation}
\end{thm}

In (D) the comparison of the two lengths can be purely qualitative.
In (W) the numerator and denominator can be very far apart
in height. Theorem~\ref{th:wide} uses this extra uniformity
even if one grants a square-root error for local shifts.

\subsect{Information about the factorization}
What if one is first told which primes occur more than once,
together with all their multiplicities? For $y\ge2$ write
\[
   \Pi_y(t)=\big((v_p(t))_{p\le y},\,t/\rad(t)\big),\qquad
   \rad(t)=\prod_{p\mid t}p.
\]
The second coordinate contains exactly this information.
The first also records the exponents of all small primes.
We measure the effect on the signs by
\begin{equation}\label{eq:variation}
 \V_b(x,y)=\frac1x\sum_\pi\abs{\sum_{\substack{n\le x\\
             \Pi_y(P_b(n))=\pi}}\lambda(P_b(n))}.
\end{equation}
Equivalently one may multiply $\lambda(P_b(n))$ by any function
of $\Pi_y(P_b(n))$ bounded in modulus by one and take the supremum
of the absolute normalized averages. Restricting to second
coordinate one gives the corresponding test for M\"obius.

\begin{thm}[Factorization data]\label{th:profiles}
For fixed $y$ the bounds for Liouville in
Theorems~\ref{th:local}--\ref{th:wide} also hold, under the
respective assumptions, for $x\V_b(x,y)$, with constants allowed
to depend on $y$. Under the assumptions of Theorem~\ref{th:local},
uniformly for $y\ge2$,
\begin{equation}\label{eq:profilegrow}
       \V_b(x,y)\ll_b
       \exp\left(-c_b\frac{\log\log x}{\log(2y)}\right)
                    \quad(c_b>0).
\end{equation}
In particular the normalized sum tends to zero if
$\log y=o(\log\log x)$. Under the assumptions of
Theorem~\ref{th:wide} we have
\begin{equation}\label{eq:profilepower}
       \V_b(x,y)\ll_b
       \exp\left(-c'_b\frac{\log x}{\log(2y)}\right)
                    \quad(c'_b>0),
\end{equation}
so one may take any $y=x^{o(1)}$.
\end{thm}

The errors in this theorem are absolute after summation.
A rare class may still have only one sign. In
Proposition~\ref{prop:equiv} we show, without any ratios
assumption, that cancellation with each fixed set of small
primes and all the repeated factors is equivalent to the
vanishing of every fixed coefficient average on the same line.

\subsect{Relation to other work}
For sign changes on quadratics see
\cite[Theorem~2]{BCG}, and for products of translates of
$n^2+1$ see \cite[Theorem~2.3]{Ter}. The almost-all result
of Browning, Sofos and Ter\"av\"ainen \cite[Theorem~1.5]{BST}
allows polynomial coefficients to vary. For the quadratic
family here one can average over short sets of heights $b$
\cite[Theorems~1.1 and 1.2]{PoulyLines} or select integers by a
divisor condition \cite[Theorem~1.2]{PoulyRoots}. These operations
change the average. Our conclusions are conditional and give
each $1\le n\le x$ weight one at a prescribed height $b$.

There is already a conditional square-root bound up to $x^\eps$
for \emph{both} signs on this line. Zhang, Zeng and Wang
\cite[Conjecture~A.1 and Corollary~A.4]{ZZW} obtain it from
generalized local--global averaging. In their notation take
$r=1$, $k=0$, $f_1(T)=T^2+b^2$ and $g_1=\lambda$ or $\mu$.
The polynomial is squarefree over $\Q$ and $g_1(p)=-1$.
Our question is what follows from a ratio of two Hecke
$L$-functions alone, in addition to the angular zero-free input.

The point of departure for our method is the treatment of the
quadratic Landau problem in \cite[Sections~2.5 and 6,
Proposition~A.3]{GWX}. That work detects a horizontal line with
angular characters and uses a derivative of the ratios formula.
Its Appendix~B concerns correlations at linear arguments and
uses a separate hypothesis on reciprocals of zeta functions.
Here all the arithmetic information comes from
\eqref{eq:ratio}. For a related construction of a line selector
with a compact range of angular frequencies see \cite[Section~2]{Tangent}.

\subsect{How the bounds arise}
The Dirichlet coefficients of $L_k(s+z)/L_k(s)$, after removing
the angular character, are functions of ideals. On $(n+i)$ they
are precisely $f_z(n^2+1)$. Two steps transfer estimates for the
ratio to the signs.

First, the angular weight for a nonzero horizontal line has
integral zero, so the part of the mean independent of $Y$ drops
out. This yields a small Dirichlet polynomial in $z$.
Second, propagation of smallness to the right half-plane and
separation of the frequencies $\log m$ recover its coefficients
up to a constant times $\sqrt{\log x/\log\log x}$. Taking the
square root of this cutoff in \eqref{eq:squares} accounts for
the exponent $1/4$. With separated heights one can instead
recover the coefficients in mean square up to $x^{2/3}$.

We start with the arithmetic needed to make this last step
precise, including the correction when $n$ and $b$ have a common
factor. Sections~\ref{sec:selector} and \ref{sec:contour} give a
common integral formula. Sections~\ref{sec:local}--\ref{sec:qual}
treat the three analytic inputs. Section~\ref{sec:groups}
allows the number of observed primes to grow.

%% file: ratios.tex
\section{Three alternative hypotheses on the same ratio}\label{sec:ratios}

We write $s=1/2+c$ and $a=c+z$. Thus $a,c$ are the shifts
from the critical line in the numerator and denominator,
respectively. We give sufficient conditions directly on averages.
This makes clear how little of the predicted main terms is used.

Write $D(Y;s,z)=P(2Y;s,z)-P(Y;s,z)$ and let $J_0$ denote any
fixed compact subinterval of $(0,\infty)$.

\subsect{Local power saving (L)}
For fixed numbers $0<\eta<1/16$, $\theta>0$,
$\kappa>2\eta$ and a closed interval $I\subset(0,\infty)$
of positive length, assume for every $J_0$ as above that
\begin{equation}\label{eq:L}
 \int_I\int_{J_0}\int_{-N^\theta}^{N^\theta}
    |D(Ny;1/2+\eta+it,z)|
        \frac{\dd t\dd y\dd z}{1+|t|}\ll_{J_0} N^{-\kappa}.
\end{equation}
Only real differences $z$ occur in this condition.

\subsect{Two lengths (D)}
For some $A>1/(2\pi)$
and a set $\sm\subset(0,\infty)$ with an accumulation point
in $(0,\infty)$, assume the following. For each fixed $z\in\sm$
and compact interval $J_0\subset(0,\infty)$, with
$s_N=1/2+4/\log N$ and $T_N=A\log\log N$,
\begin{equation}\label{eq:D}
  \int_{J_0}\int_{-T_N}^{T_N}
       |D(Ny;s_N+it,z)|\frac{\dd t\dd y}{1+t^2}=o(1)
                          \qquad(N\to\infty).
\end{equation}
No rate or individual main term is prescribed in (D).

\subsect{Separated heights (W)}
For every sufficiently small fixed $\eta>0$ and every $\eps>0$,
assume, uniformly for
\begin{equation}\label{eq:band}
  c=\eta+it,\qquad z=-\eta/2+iv,\qquad |t|\le Y^{3/5},
                      \qquad Y^{7/10}\le v\le Y^{4/5},
\end{equation}
that
\begin{equation}\label{eq:W}
 P(Y;s,z)=H(s,z)+Y^{-2a}J(s,z)+O_{\eta,\eps}(Y^{-1/2+\eps}).
\end{equation}
Here $H,J$ are independent of $Y$, of at most polynomial growth
in $1+|t|+v$ for fixed $\eta$.

\subsect{The conjectured formula}
We record the comparison with the published prediction of Waxman
\cite[(3.3), Conjecture~3.3 and p.~17]{Wax}, using the
normalizations in \cite[(2.17)--(2.20)]{GWX}. Let
$\chi=\chi_{-4}$ be the primitive quadratic character of conductor
four. Put
\begin{align*}
 A_3(a,c)&=\prod_{p\equiv3\bmod 4}
             \frac{1-p^{-2-4c}}{1-p^{-2-2a-2c}},\\
 A_1(a,c)&=\prod_{p\equiv1\bmod 4}
      \frac{(1-2p^{-1-a-c}+p^{-1-2c})(1-p^{-1-2c})}
           {(1-p^{-1-a-c})^2},\\
 G(a,c)&=\frac{\zeta(1+2a)L(1+2c,\chi)}
          {\zeta(1+a+c)L(1+a+c,\chi)}A_1(a,c)A_3(a,c).
\end{align*}
For small absolute real parts of the shifts the two products
are absolutely and uniformly convergent. Indeed the factor at
a split prime is $1-((u-w)/(1-u))^2$ with $u=p^{-1-a-c}$,
$w=p^{-1-2c}$. The expected value of \eqref{eq:ratio} up to the
conjectural error is
\begin{equation}\label{eq:model}
                G(a,c)+\frac{(\pi/2Y)^{2a}}{1-2a}G(-a,c).
\end{equation}

\begin{prop}\label{prop:inputs}
Hypotheses~1.3 and 2.5 of \cite{GWX} imply (L) and (D),
respectively. Formula \eqref{eq:model} with a uniform
$O_{\eta,\eps}(Y^{-1/2+\eps})$ error for the shifts
\eqref{eq:band} implies (W).
\end{prop}

\begin{proof}
Hypothesis~1.3 gives error $O_\eps(Y^{-\omega_H+\eps})$ for
\[
  2/\log Y\le\Re c\le1/16,\quad |\Im c|\le Y^{3/4},
                              \quad |a-c|\le1/100.
\]
Take $I=[d,2d]$ with $d>0$ small enough that
$2d<1/100$ and $1/(\zeta L(\cdot,\chi))$ is regular on
$[1-2d,1]$. This uses the pole of $\zeta$ and $L(1,\chi)\ne0$.
Choose $0<\eta<\min(1/16,\omega_H/8)$ sufficiently small.
In $G(-a,c)$ the two denominator arguments equal $1-z$.
The remaining factors give at most polynomial growth in $1+|t|$
by the ordinary vertical strip bounds. Hence for sufficiently
small $\theta>0$ the second term in \eqref{eq:model} is
$O(Y^{-2\eta-d})$ on the range of (L). The first term is bounded
there for fixed $d,\eta$ and is independent of $Y$. It cancels
in $D$. Take $\eps<\omega_H/4$ in the ratios error, decrease
$\theta$ to account for $Y=Ny,2Ny$ and choose
$2\eta<\kappa<\min(2\eta+d,3\omega_H/4)$ to absorb the logarithmic
cost of the $t$ integral. This proves (L).

Hypothesis~2.5 gives uniform $o(1)$ error for the same disc
in $z$ with
\[
 2/\log Y\le\Re c\le8/\log Y,\qquad |\Im c|\le A_0\log Y
\]
for some $A_0>0$. For $Y=Ny$ and $2Ny$, $y\in J_0$,
the shifts in (D) with $z\in I$ lie in this range for $N$
large. The first term is the same at both lengths. The second
is $O_d(Y^{-2d}(1+|t|)^C)$ for some fixed $C$, since
$L(1+2c,\chi)$ has no pole as $\Re c\to0$. This proves
\eqref{eq:D} by integration. Using integer lengths in the two
hypotheses and then rounding costs at most
$O_d(Y^{-1}(1+|t|)^C)$ in the leading term, with $O_{\eta,d}(Y^{-1})$
in (L). The bound on the reflected term applies directly at the
rounded lengths.

Finally, in \eqref{eq:band} the denominator arguments in
$G(a,c)$ and $G(-a,c)$ have real parts $1+3\eta/2$ and
$1+\eta/2$. Thus the coefficients of $1$ and $Y^{-2a}$ in
\eqref{eq:model} have the required growth. If the prediction
is made at integral lengths on a slightly wider band, rounding
again suffices. Indeed $G(a,c)\ll_\eta1$ and
$G(-a,c)\ll_{\eta,\eps}(1+|t+v|)^{\eta/2+\eps}$ by the
convexity bound for $\zeta(1-2a)$. The denominator $1-2a$
absorbs the cost of differentiating the power of $Y$.
\end{proof}

We use (W) as an explicit uniform interpretation of the
prediction in \cite{Wax} in a portion of the range where both
imaginary parts are $O(Y^{1-\eps'})$ for a fixed $\eps'>0$.
All statements about \cite{GWX} refer to the first arXiv
version. Neither condition (L) nor (D) requires uniformity for
the growing differences of shifts in (W).

\subsect{The zero-free input}
For the angular hypothesis, a proposed route is the
symmetric-power theorem in \cite[Theorem~1.3]{OAI386}
applied to the CM curve $y^2=x^3-x$. The nonzero angular
characters arise from powers of its unitary Hecke character,
as explained in \cite[Theorem~A]{Chandler}. The higher
symmetric powers used in that deduction lie outside the Lean
formalization described in \cite{OAI386}. We retain
\textup{(RH$_{\rm ang}$)} as a separate hypothesis throughout.
It gives analytic control of the contour shifts in
Section~\ref{sec:contour}. The estimates for means of ratios are
an additional input. For comparison, Ji
\cite[Theorem~1.1]{Ji} studies a shifted second moment with
two numerators, and Gao \cite[Theorem~1.1]{Gao} gives conditional
upper bounds for positive shifted moments. Here the inverse of
$L_k$ inside a complex mean plays a decisive role.

%% file: arithmetic.tex
\section{An inversion on Gaussian ideals}\label{sec:arithmetic}

Let $\muk$ be the M\"obius function on ideals of $\OO$.
The ideal coefficient of our ratio, with the angular character
removed, is
\begin{equation}\label{eq:F}
 F_z(\ra)=\sum_{\rd\mid\ra}(Q\rd)^{-z}\muk(\ra/\rd)
          =\sum_{m\ge1} B_m[\ra]m^{-z},
 \qquad
 B_m[\ra]=\sum_{\substack{\rd\mid\ra\\Q\rd=m}}\muk(\ra/\rd).
\end{equation}
In fact, for $\Re s,\Re(s+z)>1$,
\begin{equation}\label{eq:series}
       \sum_{\ra} F_z(\ra)\xi_k(\ra)(Q\ra)^{-s}
                             =\frac{L_k(s+z)}{L_k(s)}.
\end{equation}
If $(n,b)=1$, no rational prime divides $n+ib$ in $\OO$.
In particular $(n+ib)$ has no inert prime factor and at most
one prime above any split prime. The norms of its ideal divisors
run once through the divisors of $P_b(n)$, with multiplicities
of prime factors preserved. Thus $F_z((n+ib))=f_z(P_b(n))$.

\subsect{Inverting without changing the height}
The example $5+5i$ has norm $50$, just like $7+i$. But now
both primes above $5$ occur. In the first example of
Section~\ref{sec:problem}, the factor at $5$ was
$5^{-2z}-5^{-z}$. Here it is $5^{-2z}-2\cdot5^{-z}+1$.
Summing at square indices gives $-2$ instead of $\lambda(50)=-1$.
The correction need only know which primes divide the height.
Define
\begin{equation}\label{eq:hb}
                h_b(m)=\sum_{\substack{r\mid m\\\rad(r)\mid b}}\chi(r).
\end{equation}
Write $*$ for ordinary Dirichlet convolution.

\begin{lem}\label{lem:inv}
Let $f$ be any complex-valued or vector-valued function on the
positive integers. Then
\begin{equation}\label{eq:inverse}
    f(P_b(n))=\sum_{m\ge1} B_m[(n+ib)]\, (h_b*f)(m).
\end{equation}
\end{lem}

\begin{proof}
Put $P=P_b(n)$. For $m\mid P$ write
$Z^{v(m)}=\prod_{p\mid P} Z_p^{v_p(m)}$ in formal variables.
We claim that
\begin{equation}\label{eq:mass}
 \sum_{m\mid P} B_m[(n+ib)]Z^{v(m)}
  = Z^{v(P)}\prod_{p\mid P}
      (1-Z_p^{-1})(1-\ind_{p\mid b}\chi(p)Z_p^{-1}).
\end{equation}
In fact the product multiplying $Z^{v(P)}$ has a factor
$1-Z_p^{-f_\rp}$ for each prime ideal $\rp\mid(n+ib)$ above
$p$, where $Q\rp=p^{f_\rp}$. This follows from
\eqref{eq:F} by taking the squarefree complementary ideal.
If $p\mid P$ and $p\nmid b$ only one prime, of degree one,
occurs. If $p$ divides both $b$ and $P$ it divides $n$.
Thus every prime above $p$ occurs. The factor is
$(1-Z_p^{-1})^2$ for a split prime, $1-Z_p^{-2}$ for an
inert prime and $1-Z_p^{-1}$ for $2$, proving \eqref{eq:mass}.

The reciprocal of the product on the right of
\eqref{eq:mass}, expanded in $Z_p^{-1}$, is the generating
series for $h_b$ on integers supported on the primes of $P$.
Multiplying by this reciprocal and taking the coefficient of
$Z^{v(d)}$ gives
\[
          \sum_{\substack{m\mid P\\d\mid m}}
                   B_m[(n+ib)] h_b(m/d)=\ind_{d=P}
                                 \qquad(d\mid P).
\]
Multiply by $f(d)$ and sum over $d\mid P$.
\end{proof}

Since $h_b$ is the convolution of the constant function one
with $\chi(r)\ind_{\rad(r)\mid b}$, we have
\begin{equation}\label{eq:twoweights}
 (h_b*\mu)(m)=\chi(m)\ind_{\rad(m)\mid b},\qquad
 (h_b*\lambda)(m)=\sum_{\substack{rd^2=m\\\rad(r)\mid b}}\chi(r).
\end{equation}
For $5+5i$ the corrected weights at $1,5,25$ are $1,1,2$.
The factor at $5$ now contributes $1-2+2=1$ as required.

\subsect{Averages on one line}
For a bounded function $V$ supported on $[1,2]$, put
\[
 B_m(V,N,b)=\frac1N\sum_{n\ge1}V(n/N)B_m[(n+ib)],\qquad
 A(m)=(h_b*f)(m).
\]
Lemma~\ref{lem:inv} gives
\begin{equation}\label{eq:reduction}
  \frac1N\sum_{n\ge1}V(n/N) f(P_b(n))=
        \sum_{m\ge1} A(m) B_m(V,N,b).
\end{equation}
For estimates of tails one can always use
\begin{equation}\label{eq:fixednorm}
     |B_m[(n+ib)]|\ll_b\ind_{m\mid P_b(n)}.
\end{equation}
This follows directly from \eqref{eq:mass}. Outside the primes
of $b$ each coefficient is bounded by one, and at the remaining
primes by two.

\subsect{Square divisors}
Let $\rho_b(m)$ count the roots of $u^2+b^2$ modulo $m$.
By the Chinese remainder theorem this is multiplicative.
We will use
\begin{equation}\label{eq:rho}
    \rho_b(m)\ll_b 2^{\omega(m)},\qquad
           \sum_{d\le D}\rho_b(d^2)\ll_b D,
\end{equation}
where $\omega(m)$ counts distinct prime factors. For $p\nmid 2b$
there are two roots at each positive exponent if $p$ splits,
and none otherwise. At $p\mid 2b$ the count is bounded in
terms of $b$. Indeed for exponents exceeding $2v_p(b)$,
divide $u$ and $b$ by $p^{v_p(b)}$, leaving at most four unit
roots with at most $p^{v_p(b)}$ lifts each. This proves the
first assertion. At good primes $\rho_b(p^{2j})$ is at most
the number of Gaussian ideals of norm $p^j$. There are $O(D)$
ideals of norm at most $D$, by counting Gaussian integers
in a disc. Separating the finitely many bad primes and summing
their geometric series proves the second assertion.

\begin{lem}\label{lem:pell}
For $1\le D\le X^{2/3}$,
\begin{equation}\label{eq:pell}
    \sum_{d>D}\#\{1\le n\le 2X:d^2\mid P_b(n)\}
                       \ll_b X/D+X^{2/3}\log(2X).
\end{equation}
\end{lem}
\begin{proof}
This is the classical large-square argument for quadratic
values, going back to Estermann \cite[Section~2, p.~656]{Est}. Up to $X^{2/3}$
count at most $\rho_b(d^2)(2X/d^2+1)$ points and use
\eqref{eq:rho} on dyadic intervals. Beyond $X^{2/3}$ write
$n^2-jd^2=-b^2$, with $1\le j\ll_b X^{2/3}$.
If $j$ is a square the equation factors over the integers
with fixed nonzero product.

Otherwise $n+d\sqrt j$ generates an ideal dividing $(b^2)$
in the full ring of integers of $\Q(\sqrt j)$. The number of
these ideals is bounded in terms of $b$ alone, since each prime
has at most two prime ideals above it and ramification index
at most two. Two distinct positive values generating the same
ideal have quotient a unit of norm one. The larger value
divided by the smaller is $u>1$ with $u+u^{-1}\in\Z_{\ge3}$.
Thus the values, all in $[1,O_b(X)]$, are separated by a fixed
ratio. Each determines $n,d$ uniquely, giving $O_b(\log(2X))$
pairs for each $j$.
\end{proof}

%% file: profiles.tex
\section{Truncating the arithmetic expansion}\label{sec:profiles}

We give the estimates for \eqref{eq:reduction} that will be used
in all three regimes. Suppose $|V|\le1$.
For M\"obius, \eqref{eq:twoweights} and
\eqref{eq:fixednorm} give, for $2\le M\le N$,
\begin{equation}\label{eq:mutail}
 \sum_{m>M}|A(m)B_m(V,N,b)|
 \ll_b\sum_{\substack{M<m\ll_b N^2\\\rad(m)\mid b}}
                        (m^{-1}+N^{-1})
 \ll_{b,\eps} M^{-1+\eps}+N^{-1}(\log(2N))^{\omega(|b|)}.
\end{equation}
Indeed, use the root bound on the fixed set of primes of $b$
and sum their geometric series after bounding
$m^{-1}\le M^{-1+\eps}m^{-\eps}$. The case $|b|=1$ has no tail.

\subsect{Keeping the repeated factors}
For \eqref{eq:variation} use the formal basis vectors $e_\pi$
of the profiles with the norm given by the sum of absolute
coordinates. Take
\[
                        f(t)=\lambda(t)e_{\Pi_y(t)}.
\]
We may enlarge $y$ to $\max(y,|b|)$ since refining the partition
only increases the sum of absolute values. A profile can be
specified one prime at a time. At $p\le y$ the label of exponent
$j$ is $j$, and at $p>y$ it is $\max(0,j-1)$. The norm of a
product of vectors on disjoint sets of primes is the product
of their norms, by summing over the coordinates separately.

The coefficient $A(m)$ is such a product. In its factor at
$p$ with $k=v_p(m)$ the label of exponent $j$, $0\le j\le k$,
has contribution $(-1)^j h_b(p^{k-j})$. For $p>y$ all the
$h_b(p^{k-j})$ are one. The exponents zero and one there have
the same label, so their two contributions cancel whenever
$p\mid m$. At all primes $|h_b(p^l)|\le l+1$. Write $d_j$
for the $j$-fold convolution of the constant function one.
Thus $\norm{A(m)}_1\le w_y(m)\le d_3(m)$ for the multiplicative
function specified at $k\ge1$ by
\begin{equation}\label{eq:w}
               w_y(p^k)=
     \begin{cases}
           d_3(p^k) & (p\le y),\\
           k-1 & (p>y).
     \end{cases}
\end{equation}
In particular the first available positive exponent for $p>y$
is two and its weight is one. This last fact avoids losing
powers of logarithms in the next lemma.

\begin{lem}\label{lem:tail}
For fixed $y\ge\max(2,|b|)$ and $2\le M\le N^{2/3}$,
\begin{align}
  \frac1N\sum_{N\le n\le2N}
      \sum_{m>M} w_y(m)|B_m[(n+ib)]|
       &\ll_{b,y,\eps} M^{-1/2}+N^{-1/3+\eps},\label{eq:tail}\\
  \sum_{m\le M} w_y(m)^2 &\ll_{y,\eps} M^{1/2+\eps}.\label{eq:squarewt}
\end{align}
If one uses only indices supported on primes $p>y$, the
constants can be taken independent of $y$.
\end{lem}
\begin{proof}
For $M<m\le N$ use \eqref{eq:fixednorm} and count at most
$3N\rho_b(m)/m$ points per modulus. In the resulting sum
separate $m=d^2 l$, where $d$ is the product of those $p>y$
having exponent exactly two in $m$. Thus $(d,l)=1$. By
\eqref{eq:rho},
\[
          \sum_{d^2>M/l}\frac{\rho_b(d^2)}{d^2}
                   \ll_b\sqrt{l/M}.
\]
It remains to sum $w_y(l)\rho_b(l)/\sqrt l$. At $p>y$ the
allowed positive exponents start at three, so the local
factor is $1+O(p^{-3/2})$. The finitely many remaining local
series converge. If all primes of $m$ exceed $y$ the latter
factors are absent.

For $m>N$ with $w_y(m)>0$, the product of the primes appearing
with exponent one is bounded in terms of $y$. Each exponent
$k\ge2$ satisfies $\lfloor k/2\rfloor\ge k/3$. Thus $m$ has
a square divisor $D^2$ with $D\gg_y N^{1/3}$, with constant
one if all its primes exceed $y$. Lemma~\ref{lem:pell} bounds
the number of relevant $n$ by $O_{b,y}(N^{2/3}\log(2N))$.
For each such $n$, \eqref{eq:fixednorm} and
$\sum_{m\mid P_b(n)}d_3(m)=d_4(P_b(n))$
give cost $N^{o(1)}$. This proves \eqref{eq:tail}.
Finally \eqref{eq:squarewt} follows by absolute convergence of
$\sum_m w_y(m)^2 m^{-1/2-\eps}$, since positive exponents
outside a fixed set start at two.
\end{proof}

For the qualitative result, keeping finitely many coefficients
in \eqref{eq:reduction} will suffice by \eqref{eq:tail}.
The estimate \eqref{eq:squarewt} will let us use a mean square
bound in the regime of separated heights. To retain uniformity
for growing $y$ in the local regime, we return to
\eqref{eq:w} in Section~\ref{sec:groups}.

%% file: selector.tex
\section{Selecting a line with a mean-zero weight}\label{sec:selector}

Here is the passage from one horizontal line to an average
over all ideals. Its main feature for us is the exact vanishing
of a continuous integral. For $V\in C^\infty_c((0,\infty))$
supported on $[1,2]$, define
\[
  \mathcal A_z(V,N,b)=\frac1N\sum_{n\ge1}V(n/N)F_z((n+ib))
                           =\sum_{m\ge1} B_m(V,N,b)m^{-z}.
\]
For a smooth test $B$ of compact support in $(0,\infty)^2$ put
\[
   \Ll_{N,z}(B)=\frac1{N^2}\sum_{\ra}\sum_{k\ge1}
       B(k/N,Q\ra/N^2) F_z(\ra)\xi_k(\ra).
\]
We write $\widehat{\rho}(w)=\int_\R \rho(u)e^{-2\pi iuw}\dd u$.
Take a nonnegative smooth $\rho$ supported in $(1,3)$ with
$\sum_{\nu\in\Z}\rho(u+\nu)=1$. Such a function is obtained
by dividing a bump positive on an interval of length greater
than one by its periodization. Then
$\widehat\rho(j)=\ind_{j=0}$ at all integers $j$.

The angular phase of a point $n+ih$ near the positive real
axis is approximately $4ikh/|n+ih|$. We subtract the
corresponding phase with $h=b$ through the weight
\begin{equation}\label{eq:C}
 C(y,u)=V(\sqrt u)\frac{2}{\pi\sqrt u}
             \rho\left(\frac{2y}{\pi\sqrt u}\right)
                        \exp(-4iby/\sqrt u).
\end{equation}
It satisfies
\begin{equation}\label{eq:integralzero}
          \int_0^\infty C(y,u)\dd y
                   =V(\sqrt u)\widehat\rho(b)=0.
\end{equation}
The nonzero height of the line is essential here. We also need
a second test that detects no line at all.

\begin{lem}\label{lem:select}
Write $C_q(y,u)=q^{-1}C(y/q,u)$ for a positive integer $q$.
For $\Re z\ge-\beta$, with $\beta\ge0$ fixed,
\begin{align}
  \Ll_{N,z}(C)&=\mathcal A_z(V,N,b)
               +O_{b,\beta,\eps}(\norm V_{C^1}N^{-2+2\beta+\eps}),
                   \label{eq:sel}\\
  \Ll_{N,z}(C_q)&=O_{b,q,\beta,\eps}
     (\norm V_\infty N^{-2+2\beta+\eps})\qquad(q\nmid b).
                    \label{eq:kill}
\end{align}
The implied constants are independent of $\Im z$.
\end{lem}
\begin{proof}
Represent each ideal by the unique generator $n+ih$ with
$\theta=\arg(n+ih)\in(-\pi/4,\pi/4]$. Set
$R=|n+ih|=N\sqrt u$. Poisson summation gives
\begin{equation}\label{eq:poisson}
 \frac1N\sum_{k\ge1} C_q(k/N,u)e^{4ik\theta}
   =V(\sqrt u)\sum_{\nu\in\Z}
        \widehat\rho\big(b-qR\theta+q\pi R\nu/2\big).
\end{equation}
All terms with $\nu\ne0$ together are $O_{q,b,A}(\norm V_\infty
N^{-A})$ for each $A$, since $N\le R\le2N$. Also
$R\theta=h+O(|h|^3/N^2)$ and $|R\theta|\asymp |h|$.
The segment from $h$ to $R\theta$ stays on the same side of
zero with absolute value at least $|h|$. Rapid decay of
$\widehat\rho'$ therefore gives, for any fixed $B_0>0$,
\[
      \widehat\rho(b-qR\theta)
       =\ind_{qh=b}+O_{b,q,B_0}(N^{-2}(1+|h|)^{-B_0}).
\]
This proves the asserted selection. In the case $q=1,h=b$,
replacing $V(R/N)$ by $V(n/N)$ costs $O_b(\norm V'_\infty N^{-2})$
per point, using the zero extension of $V$ across the endpoints.

Finally $|F_z(\ra)|\le (Q\ra)^\beta\tau_K(\ra)$ where
$\tau_K$ counts ideal divisors. We have
$\tau_K(\ra)\le\tau(Q\ra)^2$ with $\tau=d_2$ the ordinary
divisor function.
There are $O(N)$ points for each $h$, and \eqref{eq:poisson}
has already used one factor $1/N$. Summing the errors with
$B_0>1$ proves the lemma.
\end{proof}

\subsect{A uniform bound on every line}
We will use the following elementary estimate both to propagate
bounds in $z$ and to approximate radial weights. The height $h$
can now vary and can be zero.
\begin{lem}\label{lem:line}
For any $\sigma>0$, $R\ge1$ and integer $|h|\le2R$,
\begin{equation}\label{eq:linemass}
 \sum_{1\le n\le2R}\sum_{m\ge1}
    |B_m[(n+ih)]|m^{-\sigma}\ll_\sigma R.
\end{equation}
In particular $\sum_m|B_m(V,N,b)|m^{-\sigma}
\ll_\sigma\norm V_\infty$ for $N\ge |b|$.
\end{lem}
\begin{proof}
The ideal divisor sum at a given $n$ is bounded by
\[
 \prod_{p\mid n^2+h^2}(1-p^{-\sigma})^{-2}
     \le\sum_{\substack{d\mid n^2+h^2\\d\ {\rm squarefree}}}
                   C_\sigma^{\omega(d)}d^{-\sigma}.
\]
This uses at most two primes above each $p$ and a fixed
$C_\sigma$ with $(1-p^{-\sigma})^{-2}\le1+C_\sigma p^{-\sigma}$.
For squarefree $d$ the number of roots is at most
$2^{\omega(d)}$ even when $h=0$. Up to $d=R$ there are
$O(R/d)$ points per residue class. The majorant after summation
is $O_\sigma(R)$ since
$\sum_d (2C_\sigma)^{\omega(d)}d^{-1-\sigma}<\infty$.
For $d>R$ the cost per $n$ is $R^{-\sigma+o(1)}$ by the
divisor bound applied to $n^2+h^2\le8R^2$.
\end{proof}

%% file: shifts.tex
\section{An integral of the mean ratio}\label{sec:contour}

For a function $B(y,u)$ let
$\wt B(y,s)=\int_0^\infty B(y,u)u^{s-1}\dd u$.
Initially, for a smooth compactly supported test and
$\Re z>-1/2$, \eqref{eq:series} gives
\begin{equation}\label{eq:mellin}
 \Ll_{N,z}(B)=\frac{1}{2\pi i}\int_{(2)}N^{2s-1}
       \left(\frac1N\sum_{k\ge1}
          \wt B(k/N,s)\frac{L_k(s+z)}{L_k(s)}\right)\dd s .
\end{equation}
Here $(\sigma)$ denotes an upward line of integration at real
part $\sigma$. One factor $N^{-1}$ normalizes the average over
$k$. The other explains the exponent $2s-1$.

\subsect{Bounds for shifting the contour}
For clarity we give details of the uniformity in $k$, including
a bound near the critical line. For $k\ge1$, the completion
$\pi^{-s}\Gamma(s+2k)L_k(s)$ is entire and invariant under
$s\mapsto 1-s$. This is the angular functional equation
underlying \cite[(3.5)]{Wax}. Indeed apply Poisson summation to
\[
           \Theta_k(u)=\sum_{w\in\OO}w^{4k}\exp(-\pi u|w|^2).
\]
Differentiating the Fourier transform of the planar Gaussian
gives $\Theta_k(u)=u^{-1-4k}\Theta_k(1/u)$, the Fourier factor
being $(-i)^{4k}=1$. The Mellin integral at $s+2k$ equals
$4\pi^{-2k}$ times the completion and converges at both ends.
It also gives growth at most exponential in $|\Im s|$ on
bounded strips for each fixed $k$ after division by the
gamma factor. On $\Re s=-1$ the gamma quotient has size
$O((2+k+|\Im s|)^3)$ by the gamma recurrence. The Euler
product on $\Re s=2$ and the Phragm\'en--Lindel\"of principle
therefore give
\begin{equation}\label{eq:poly}
    |L_k(s)|\ll (2+k+|\Im s|)^C \qquad(-1\le\Re s\le 3)
\end{equation}
with an absolute $C$, by dividing by a fixed power of $2+k+s$.
Further to the right use absolute convergence.

\begin{lem}\label{lem:invL}
Under \textup{(RH$_{\rm ang}$)}, for $0<\delta<1/2$ and
$1/2+\delta\le\Re s\le2$,
\begin{equation}\label{eq:invL}
  \log^+|1/L_k(s)|\ll \log(2+k+|\Im s|)\log(2/\delta).
\end{equation}
\end{lem}
\begin{proof}
Set $U=2+k+|\Im s|$. In the disc about $s_0=2+i\Im s$ of
radius $1.9$ the function is bounded by $U^{O(1)}$.
At the centre the Euler product gives $|L_k(s_0)|\gg1$.
Jensen's formula bounds the number of zeros in radius $1.8$
by $O(\log U)$, with multiplicity. Choose a radius between
$1.75$ and $1.8$ with no zeros on its circle. Divide out the
Blaschke factors for its interior zeros. On this disc the
resulting zero-free function $g$ still satisfies
$|g|\le U^{C_1}$ by its boundary values, and $|g(s_0)|\gg1$.
Apply Harnack's inequality to $(C_1+1)\log U-\log|g|$ on
radius $1.5$. It gives $|g(s)|\ge U^{-C_2}$ there. Each factor
removed has modulus $\gg\delta$ at $s$. Indeed with radius
$r$ and zero $\rho$ its modulus is
$r|s-\rho|/|r^2-\overline{(\rho-s_0)}(s-s_0)|$, and
$|s-\rho|\ge\delta$. Multiplication proves \eqref{eq:invL}.
\end{proof}

Thus at fixed $\eta>0$ the contour in \eqref{eq:mellin} moves
to $1/2+\eta$ with at most polynomial growth in $k,|\Im s|$
and $|\Im z|$ on the intervening strip when the real parts of
$z$ are as in (L) or (W). For (D) we will first modify the
radial weight to control the cost in \eqref{eq:invL} when
$\delta$ tends to zero.

\subsect{The identity used in each range}
Partial summation expresses the parentheses in
\eqref{eq:mellin} exactly as
\begin{equation}\label{eq:partial}
          -\int_0^\infty y\,\partial_y\wt B(y,s)
                                  P(Ny;s,z)\dd y .
\end{equation}
For $B=C$ the integral of $y\,\partial_y\wt C$ is zero by
\eqref{eq:integralzero}. For $B=C-C_q$ expression
\eqref{eq:partial} equals
\begin{equation}\label{eq:compare}
    \int_0^\infty y\,\partial_y\wt C(y,s)
                \big(P(qNy;s,z)-P(Ny;s,z)\big)\dd y .
\end{equation}
Both formulas use $y$ in a fixed compact subset of $(0,\infty)$.

Here is a common bound for all the sharp cutoff arguments.
For $0<\Delta\le1/4$ take a smooth $V_\Delta$ supported on
$[1,2]$, between zero and one, equal to one on
$[1+\Delta,2-\Delta]$, with $j$th derivatives
$O_j(\Delta^{-j})$. For instance use a fixed smooth transition
at each end. Then for fixed nonnegative integers $j,B_0$,
$t=\Im s$ and $1/2\le\Re s\le2$,
\begin{equation}\label{eq:decay}
   |\partial_y^j\wt C(y,s)|
      \ll_{b,j,B_0}
          (1+|t|)^{-1}(1+\Delta|t|)^{-B_0}.
\end{equation}
Indeed, on changing variable to $\log u$ the $L^1$ norm of
the first derivative of the amplitude is bounded. That of its
$(B_0+1)$st derivative is $O(\Delta^{-B_0})$, as the transitions
have length $O(\Delta)$. No $y$-derivative hits $V_\Delta$.
Integrating by parts proves the estimate. For fixed smooth $V$
one has rapid decay with constants depending on $V$.

%% file: local.tex
\section{Recovering coefficients from a short interval of shifts}\label{sec:local}

Write $V_0=\ind_{(1,2]}$. Under (L) and
\textup{(RH$_{\rm ang}$)} the mean on the line has a power
saving on average over the shifts:
\begin{equation}\label{eq:localave}
   \int_I |\mathcal A_z(V_0,N,b)|\dd z\ll_b N^{-\delta}
                                  \qquad(\delta>0).
\end{equation}
To see this take $\Delta=N^{-\alpha}$ with
$0<\alpha<\min(1/2,\theta/4)$, and use $V_\Delta$ in $C$.
Set $q=2^j>|b|$ and $B=C-C_q$. The errors in changing the
weight and applying Lemma~\ref{lem:select} are
$O_b(N^{-\alpha+o(1)}+N^{-2+\alpha+o(1)})$ by the divisor
bound. Shift \eqref{eq:mellin} to $1/2+\eta$. The part where
$|t|>N^{\theta/2}$ is $O_b(N^{-2})$ by
\eqref{eq:decay} and Lemma~\ref{lem:invL}, using a sufficiently
large fixed $B_0$. Elsewhere \eqref{eq:compare} involves
\begin{equation}\label{eq:telescope}
        P(qNy;s,z)-P(Ny;s,z)
                 =\sum_{l=0}^{j-1}D(2^lNy;s,z).
\end{equation}
Use \eqref{eq:decay}, change $y$ to $2^l y$ in each bound
and integrate in $z$. By (L) the result is $O_b(N^{2\eta-\kappa})$.
This proves \eqref{eq:localave}.

\subsect{A coefficient lemma}
We now face an analytic problem about ordinary Dirichlet series.
There are two costs. Smallness on $I$ weakens as one moves
right to make the large indices negligible. To distinguish an
index $m$ from its neighbours it also takes an interval of
imaginary parts of length comparable to $m$ in our argument. See also Henriksson
\cite[Sections~5 and 10]{Hen} for propagation from real
divisor moments in the Bateman--Horn problem. Here we need
simultaneous recovery at a growing number of Dirichlet indices.

\begin{lem}\label{lem:extract}
Fix a closed interval $I\subset(0,\infty)$ of positive length,
$0<\sigma<\min I$ and $\delta>0$. Suppose
\[
  F(z)=\sum_{m\ge1} b_m m^{-z},\qquad
  \sum_m |b_m|m^{-\sigma}\le C_0,\qquad
  \int_I |F(z)|\dd z\le N^{-\delta},
\]
where $C_0\ge1$ is fixed. With $L=\log N$ there exist constants
$c_1,c_2>0$ depending only on these data such that for large $N$,
\begin{equation}\label{eq:extract}
       |b_m|\le\exp\left(-c_1\sqrt{\frac{L}{\log(2m)}}\right)
                 \quad(1\le m\le c_2\sqrt{L/\log L}).
\end{equation}
\end{lem}

\begin{proof}
Set $f(w)=F(\sigma+w)$ and
\[
  J_1=\{d\in I-\sigma: |f(d)|\le 2N^{-\delta}/|I|\}.
\]
This compact set has length at least $|I|/2$ by Markov's
inequality, though it may depend on $N$.
On $\Re w>0$ off the set $J_1$ use the positive harmonic
function
\[
          g(w)=\int_{J_1}\log\abs{\frac{w+d}{w-d}}\dd d .
\]
It vanishes on the imaginary axis and is $O(1/|w|)$ at infinity.
It extends continuously across $J_1$, since the integral
of the logarithmic singularity on a neighbourhood of length
$h$ there is $O(h(1+|\log h|))$ uniformly. In particular $g$ on $J_1$ is bounded above by a
fixed $M_0>0$ independent of $J_1$, by integration over the
whole interval $I-\sigma$.
The subharmonic maximum principle gives
\[
             \log|f(w)|\le\log C_0-\delta L\,g(w)/(2M_0) .
\]
Indeed the bound holds on $J_1$ and the axis for large $N$, and on a
semicircle of radius $R$ one may add $O(L/R)$ and then let
$R\to\infty$ at fixed $N$. For $w=v+it$ with $v$ large and
$|t|\le v$, each integrand equals
$\tfrac12\log(1+4dv/|w-d|^2)\gg_{I,\sigma} 1/v$. Since $|J_1|\ge |I|/2$,
\begin{equation}\label{eq:green}
              |f(v+it)|\le C_0\exp(-c L/v)
                        \qquad(|t|\le v)
\end{equation}
for some fixed $c>0$.

For each $m$ we construct a weight $U_m$ with $L^1$ norm at
most two, supported on $[-100m,100m]$, satisfying
\begin{equation}\label{eq:pick}
        \int U_m(t) j^{-it}\dd t=\ind_{j=m}
                           \qquad(1\le j\le2m).
\end{equation}
This is a finite separated-frequency argument of the type
used in Ingham's inequalities \cite[Theorem~1]{Ing}. For $T=100m$ put
$u(t)=(1-|t|/T)_+/T$ and
$A_{hj}=\int u(t)(h/j)^{it}\dd t$ for $1\le h,j\le2m$.
The diagonal entries are one. Off the diagonal the triangular
weight gives
\[
       |A_{hj}|\le\frac4{T^2|\log(h/j)|^2}
                   \le\frac{16m^2}{T^2(h-j)^2}.
\]
Each off-diagonal row sum in modulus is less than $1/2$.
The inverse has absolute row sums at most two by a geometric
series. Take $U_m(t)=u(t)\sum_h(A^{-1})_{mh}h^{it}$.

Choose $v=\alpha\sqrt{L/\log(2m)}$ with $0<\alpha^2<c/2$.
By reducing $c_2$ we have $100m\le v$ for all $m$ in
\eqref{eq:extract}. Applying \eqref{eq:pick} to $f(v+it)$
eliminates all indices up to $2m$ except $m$, so
\[
 |b_m|m^{-\sigma}\le
      2C_0\big(\exp(v\log m-cL/v)+2^{-v}\big).
\]
Here the second term bounds the tail using the initial weighted
absolute sum. Since $\log m=o(v)$ uniformly in the stated
range, \eqref{eq:extract} follows.
\end{proof}

\subsect{Proof of Theorem~\ref{th:local}}
Apply Lemma~\ref{lem:extract} using Lemma~\ref{lem:line} and
\eqref{eq:localave}, decreasing $\delta$ to absorb the constant.
In \eqref{eq:reduction}, take a common cutoff
$M=c_2'\sqrt{\log N/\log\log N}$ with $c_2'>0$ small enough. Every coefficient up to $M$
is $O_b(e^{-c'M})$. The weights there cost at most $d_3(m)$
in norm. By Lemma~\ref{lem:tail} the error for each fixed $y$
in the vector sum is $O_{b,y}(M^{-1/2})$. This gives the
Liouville bound and its fixed-$y$ extension on $(N,2N]$.
For M\"obius use \eqref{eq:mutail}, choosing its $\eps$ smaller
than the one requested. For $|b|=1$ only $m=1$ contributes, so
\eqref{eq:extract} gives the sharper bound.

For the sharp sum up to $x$ use $N=x/2,x/4,\ldots$ down to
$N\ge\sqrt x$. In this range $\log N\asymp\log x$ and the
lengths form a geometric series. The remaining $O(\sqrt x)$
terms are bounded by one in norm. This completes the proof.

%% file: separated.tex
\section{Separating the two heights}\label{sec:wide}

We turn to (W). There is now enough space to perform Fourier
inversion directly in the shift. A potential obstruction is the
second term in \eqref{eq:W}, which is too large to discard by
size. We choose the numerator so high that this term oscillates
rapidly in the length of the average.

\begin{lem}\label{lem:wide}
Assume \textup{(RH$_{\rm ang}$)} and (W).
For fixed $0<\gamma<3/4$ and every $\eps>0$,
\begin{equation}\label{eq:bessel}
 \left(\sum_{m\le N^\gamma}|B_m(V_0,N,b)|^2\right)^{1/2}
                      \ll_{b,\gamma,\eps} N^{-1/2+\eps}.
\end{equation}
\end{lem}
\begin{proof}
Fix a sufficiently small $\eta>0$. Take
$T=N^{3/4}$, $T\le v\le2T$ and $z=-\eta/2+iv$.
We first show that, uniformly on this interval,
\begin{equation}\label{eq:widepoly}
        |\mathcal A_z(V_0,N,b)|
                      \ll_{b,\eta,\eps} N^{-1/2+2\eta+\eps}.
\end{equation}
Use $\Delta=N^{-1/2}$ in \eqref{eq:decay}. The cost at the
endpoints is $O_b(N^{-1/2+\eta+o(1)})$ since $|F_z|\le
N^{\eta+o(1)}$ on our annulus. Lemma~\ref{lem:select} costs
$O_{b,\eps}(N^{-3/2+\eta+\eps})$. Shift \eqref{eq:mellin}
to $\Re s=1/2+\eta$. By \eqref{eq:poly},
\eqref{eq:invL} and \eqref{eq:decay} the part with
$|t|>N^{11/20}$ costs $O_b(N^{-2})$ for $B_0$ sufficiently large.

At the remaining heights, (W) applies at $Y=Ny$ throughout
\eqref{eq:partial} since $y$ stays in a fixed compact subset
of $(0,\infty)$. The term $H$ again vanishes.
The reflected term contains
\[
           \int_0^\infty y^{1-2a}\partial_y\wt C(y,s)\dd y .
\]
Its frequency in $\log y$ is $-2(t+v)$ of magnitude
$\gg T$. By \eqref{eq:decay} the integral is $O_{b,B}(T^{-B})$
for any fixed $B>0$, using integration by parts in $y$.
This absorbs the growth of $J$ as well as the integration
length and all powers of $N$ outside the integral.
The error in (W), used with $\eps/2$, contributes at most
$O_{b,\eta,\eps}(N^{-1/2+2\eta+\eps/2}\log N)$. This proves
\eqref{eq:widepoly}.

To finish, take a nonnegative smooth $W$ supported in $(1,2)$
with integral one and use the measure $W(v/T)\dd v/T$.
Write $b_j=B_j(V_0,N,b)$. The inner product of
$\sum_j b_j j^{\eta/2-iv}$ with $m^{-iv}$ is
\[
                b_m m^{\eta/2}+O(N^{-10})
                         \qquad(m\le N^\gamma).
\]
Indeed $|\log(j/m)|\gg N^{-\gamma}$ for every other index,
so rapid decay of $\widehat W$ absorbs
$\sum_j |b_j|j^{\eta/2}\ll_b N^{\eta+o(1)}$.
The same separation gives a Gram matrix for
$(m^{-iv})_{m\le N^\gamma}$ differing from the identity by
$O(N^{-10})$ in operator norm, using the row sums.
Thus the sum of squares of the inner products is at most twice
the squared norm of the polynomial. Apply \eqref{eq:widepoly}
with a smaller $\eps$ and take $\eta$ sufficiently small in
terms of the desired exponent. Since $m^{\eta/2}\ge1$, this
gives \eqref{eq:bessel}.
\end{proof}

\subsect{Proof of Theorem~\ref{th:wide}}
Use \eqref{eq:reduction} with $M=N^{2/3}$.
For M\"obius the coefficient sequence $A(m)$ up to $M$
has Euclidean norm $O_b((\log(2N))^{O_b(1)})$ by
\eqref{eq:twoweights}. Cauchy--Schwarz,
Lemma~\ref{lem:wide} and \eqref{eq:mutail} give the second
bound in \eqref{eq:wide} on a dyadic interval.

The square indices cost $M^{1/4}$ in Euclidean norm. Even with
all the recorded exponents and fixed $y$ their replacement
$w_y$ costs $O_{y,\eps}(M^{1/4+\eps})$ by
\eqref{eq:squarewt}. Thus the normalized bound in this case
is, up to $O_{b,y,\eps}(N^\eps)$ as a multiplicative factor,
\[
                 N^{-1/2}M^{1/4}+M^{-1/2}+N^{-1/3},
\]
using \eqref{eq:tail} for the last two terms. Our choice of $M$
balances all three. Dyadic summation proves
Theorem~\ref{th:wide} and the separated-heights part of
Theorem~\ref{th:profiles}.

%% file: qualitative.tex
\section{A comparison of two lengths suffices}\label{sec:qual}

We prove Theorem~\ref{th:qual}. The cost $N^{2\Re c}$ of
\eqref{eq:mellin} must now stay bounded, and the height available
in (D) is only $A\log\log N$. To use such a short segment we
first approximate the radial part of the test uniformly for the
arithmetic sum.

\subsect{A norm for radial approximation}
Fix $z>0$ and restrict $y$ to a fixed compact subinterval of
$(0,\infty)$. For smooth tests supported in this range of $y$
and $0<\eps_0<1/2$ put
\[
  b_B(u)=\max_{0\le j\le3}\sup_y|\partial_y^j B(y,u)|,\qquad
  \norm B_*=\sup_{u>0}
         \max(u^{1/2-\eps_0},u^{1+\eps_0})b_B(u).
\]
We claim that
\begin{equation}\label{eq:continuity}
            |\Ll_{N,z}(B)|\ll_{z,\eps_0}\norm B_*
\end{equation}
uniformly for $N\ge2$, with the support interval understood.
Indeed, for the generators in Lemma~\ref{lem:select} with
$R\le |n+ih|<2R$, the sum over $k$ of $B(k/N,u)\xi_k((n+ih))$
has modulus
\[
               \ll N b_B(u)(1+N|h|/R)^{-3}.
\]
This follows by three finite differences in $k$, using
$|1-e^{4i\theta}|\gg |\theta|\gg|h|/R$, or the trivial bound
near zero. By Lemma~\ref{lem:line}, summing first over $n$ and
then over $h$ gives the contribution of the annulus to
$\Ll_{N,z}$ bounded by
\[
       \ll_z \big(R/N+(R/N)^2\big)
           \sup_{(R/N)^2\le u\le4(R/N)^2} b_B(u).
\]
Summing the two geometric tails over $R=1,2,4,\ldots$ proves
\eqref{eq:continuity} even without compact support in $u$.

\subsect{Mellin decay}
Take $A$ as in (D). Choose $0<\alpha<2\pi$ with
$\alpha A>1$, then $\eps_0>0$ small enough that
$\alpha(1/4+2\eps_0)<\pi/2$. Multiply the Mellin transform by
\[
       E_\tau(s)=\exp\{\tau(1-\cos(\alpha(s-3/4)))\},
                              \qquad 0<\tau\le1.
\]
At $1/2-2\eps_0\le\Re s\le1+2\eps_0$ it satisfies
\begin{equation}\label{eq:double}
       |E_\tau(s)|\ll\exp(-c\tau e^{\alpha|\Im s|})
\end{equation}
for a fixed $c>0$, by taking the real part of the cosine.
The choice $3/4$ puts the two bounding lines $\Re s=1/2,1$
at equal distance from the centre.

Fix $V$ smooth and take $q=2^j>|b|$. Set $B=C-C_q$.
Write $B_\tau$ for the inverse Mellin transform of
$E_\tau(s)\wt B(y,s)$ on $\Re s=1+\eps_0$. The contour can
also be taken at $1/2-\eps_0$. Use the latter line for $u<1$
and the former for $u\ge1$. By dominated convergence for the
transform and its first three $y$-derivatives,
\begin{equation}\label{eq:limit}
                   \norm{B_\tau-B}_*\longrightarrow0
                             \qquad(\tau\downarrow0).
\end{equation}
Indeed, on each line the weight in the norm cancels the modulus
of $u^{-s}$. The support in $y$ stays fixed.

\subsect{Using (D)}
Fix $\tau>0$ and $z\in\sm$. Insert the inverse transform for
$B_\tau$ in the definition of $\Ll_{N,z}$.
Equation \eqref{eq:mellin} holds on $1+\eps_0$ with
$\wt B$ replaced by $E_\tau\wt B$, by absolute convergence.
Cut at $|\Im s|=T_N$ and move to $s_N=1/2+4/\log N$.
On the horizontal segments Lemma~\ref{lem:invL} bounds the
reciprocal $L$-function by
$\exp(O((\log N)\log\log N))$. This also covers the other
growth factors by \eqref{eq:poly}. The factor
$\exp(-c\tau(\log N)^{\alpha A})$ in \eqref{eq:double} makes
both segments negligible. The tails on the original line are
negligible by absolute convergence and the same decay.

On the remaining segment $|N^{2s-1}|=e^8$. In
\eqref{eq:compare} use \eqref{eq:telescope} at $s=s_N+it$.
The factor $y\,\partial_y\wt C(y,s)E_\tau(s)$ is
$O_{b,V}((1+t^2)^{-1})$. Changing $y$ to $2^l y$ in each
bound and applying (D) gives $\Ll_{N,z}(B_\tau)=o(1)$ as
$N\to\infty$ at fixed $\tau$. By \eqref{eq:continuity} and
\eqref{eq:limit} we can then let $\tau$ tend to zero.
Since $q\nmid b$, Lemma~\ref{lem:select} proves
\[
                    \mathcal A_z(V,N,b)\to0\qquad(z\in\sm).
\]

\subsect{What cancellation on a single line means}
For $V$ fixed write
\[
             \V_b(V,N,y)=\frac1N
       \norm{\sum_{n\ge1}V(n/N)\lambda(P_b(n))
                               e_{\Pi_y(P_b(n))}}_1 .
\]
The following equivalence isolates exactly the arithmetic
information in the preceding conclusion.

\begin{prop}\label{prop:equiv}
For any fixed nonzero $b$ and fixed bounded $V$ supported on
$[1,2]$, the following are equivalent without analytic assumptions:
\begin{enumerate}
 \item $\mathcal A_z(V,N,b)\to0$ for every $z$ in a subset
 of $(0,\infty)$ with an accumulation point in $(0,\infty)$.
 \item $B_m(V,N,b)\to0$ for each fixed $m$.
 \item $\V_b(V,N,y)\to0$ for each fixed $y\ge2$.
\end{enumerate}
Under these conditions the convergence in the first assertion
holds uniformly in each half-plane $\Re z\ge\sigma>0$.
\end{prop}
\begin{proof}
The functions $\mathcal A_z$ are holomorphic in $z$ and locally
uniformly bounded on $\Re z>0$ by Lemma~\ref{lem:line}.
Vitali's convergence theorem applied along any sequence
$N\to\infty$ gives convergence to zero on compact subsets.
For each fixed $m$ and $U>1$,
\[
 \frac1{2U}\int_{-U}^{U}\mathcal A_{2+it}(V,N,b)m^{2+it}\dd t
                 = B_m(V,N,b)+O_{m,V}(1/U).
\]
Indeed $\inf_{j\ne m}|\log(j/m)|>0$ and
$\sum_j|B_j(V,N,b)|j^{-2}$ is uniformly bounded.
Let $N\to\infty$ and then $U\to\infty$.

For the implication from 2 to 3, truncate
\eqref{eq:reduction} at $M$ fixed. The terms through $M$
tend to zero. Apply Lemma~\ref{lem:tail} after scaling $V$ to
have supremum norm at most one, then let $M\to\infty$.
For the converse take $y\ge\max(2,m,|b|)$. By \eqref{eq:mass},
$B_m[(n+ib)]/\lambda(P_b(n))$ is a bounded function of
$\Pi_y(P_b(n))$. Indeed at $p\le y$ the local exponents are
known. At $p>y$ the local coefficient for exponent zero in
$m$ equals the Liouville sign for exponents zero and one in
$P_b(n)$, and vanishes for all higher exponents. Thus 3 implies 2.

Finally, by Lemma~\ref{lem:line} on the line $\Re z=\sigma/2$,
\[
       \sum_{m>M}|B_m(V,N,b)|m^{-\sigma}
                   \ll_{\sigma,V} M^{-\sigma/2}.
\]
This gives the uniform assertion from 2 and completes the
equivalence.
\end{proof}

\subsect{Conclusion for (D)}
We have proved the first assertion for each fixed smooth $V$
under (D) and \textup{(RH$_{\rm ang}$)}. The third gives the
claim with that weight for Liouville and, by restricting to
squarefree values, for M\"obius as well.
For $V_\Delta$ the norm of the error on changing
back to $V_0$ is at most $2\Delta+O(1/N)$ in the original
normalized sign sums. Thus we can let $\Delta\downarrow0$
after $N\to\infty$. Summing the dyadic intervals as in
Section~\ref{sec:local} concludes the proof.

%% file: groups.tex
\section{Recording a growing set of primes}\label{sec:groups}

It remains to prove \eqref{eq:profilegrow} and \eqref{eq:profilepower}. Simply paying for
every small prime in the Euler product of Lemma~\ref{lem:tail}
would severely restrict $y$. We adapt the grouping of primes
in the fundamental lemma of sieve theory \cite{Sieve}. The
truncation used here must allow repeated factors and bound
the sum over all labels.

\begin{prop}\label{prop:transfer}
Let $2\le M\le N^{1/10}$ and $y\ge\max(2,|b|)$. Put
\[
  \E_b(N,M)=\sum_{m\le M}
              d_3(m)|B_m(V_0,N,b)|.
\]
For $f(t)=\lambda(t)e_{\Pi_y(t)}$ one has, unconditionally,
\begin{equation}\label{eq:transfer}
  \frac1N\norm{\sum_{N<n\le2N} f(P_b(n))}_1
      \le \E_b(N,M)+O_b\left(\exp\left(-c\,\frac{\log M}
                                                {\log(2y)}\right)\right)
\end{equation}
for some $c>0$.
\end{prop}

\begin{proof}
Set $U=\log M/\log(2y)$. It suffices to treat $U$ larger than
a suitable constant. Write $P=u^2+b^2$ for $N<u\le2N$.

Before averaging, expand
\begin{equation}\label{eq:prod}
           \sum_{m\ge1} B_m[(u+ib)] A(m)
\end{equation}
as a product on disjoint sets of primes using the exponent
labels of Section~\ref{sec:profiles}. Any subproduct of \emph{complete} local sums has norm one.
Indeed Lemma~\ref{lem:inv} applies separately at each prime,
where it recovers the mass of sign $(-1)^{v_p(P)}$ on the
label of $v_p(P)$.
Any selection of indices $m\le M$ in \eqref{eq:prod} independent
of $u$ is already covered after averaging by the corresponding
sum in $\E_b$, since $\norm{A(m)}_1\le d_3(m)$.

First replace the complete product on $p>y$ by the sum $S_*$
with indices $m\le M^{1/2}$ there. As the other product remains
complete, the mean norm of the error is $O_b(M^{-1/4})$.
This follows from \eqref{eq:tail} restricted to primes $p>y$,
with cutoff $M^{1/2}$ and, say, $\eps=1/10$.
Also the absolute majorant
for $S_*$ has bounded root sum:
\begin{equation}\label{eq:largesum}
        \sum_{m:\ p\mid m\Rightarrow p>y}
                     w_y(m)\rho_b(m)/m\ll_b1,
\end{equation}
by the Euler product starting at squares.

Divide the remaining primes into
\[
        \PP_j=\{p:y^{2^{-j-1}}<p\le y^{2^{-j}}\}
                            \qquad(j=0,1,\ldots).
\]
Only finitely many groups are nonempty. The sum of $1/p$
in each is bounded absolutely by Mertens' estimate or by
partial summation with Chebyshev's bound. Replace the complete
product $T_j$ in this group by $S_j$ retaining the indices
with
\[
            \Omega(m)\le k_j=\lfloor U\,2^{j/2}/10\rfloor.
\]
We have $1/2+\frac1{10}\sum_{j\ge0}2^{-j/2}<1$. Thus the
product of the retained indices, including the one from $S_*$,
is at most $M$. The selection is independent of $u$.

Write $d_4(l)=\sum_{d\mid l}d_3(d)$. With indices restricted
to primes in $\PP_j$, we claim
\begin{align}
  \norm{S_j}_1&\ll_b
       \sum_{\substack{m\mid P\\\Omega(m)\le k_j}}d_3(m),\label{eq:sj}\\
  \norm{T_j-S_j}_1&\ll_b
       \sum_{\substack{l\mid P\\\Omega(l)= k_j+1}}d_4(l).
                       \label{eq:tj}
\end{align}
The first follows from the local proof of \eqref{eq:fixednorm}
restricted to this group. If the part of $P$ in the group has
at most $k_j$ factors with multiplicity, the error is zero.
Otherwise every $m$ in \eqref{eq:sj} extends to an $l$ in
\eqref{eq:tj} by adjoining factors of $P/m$ in the same group.
For each such $l$ the sum of weights of its divisors is $d_4(l)$.
At least one such $l$ occurs and $\norm{T_j}_1=1$, proving
the second bound.

Replace $T_j$ by $S_j$ in order starting at $j=0$. At stage
$j$ multiply \eqref{eq:tj} by the bounds for $S_*$ and the
earlier $S_i$. The remaining complete product has bounded norm.
The indices in the majorants are supported on disjoint sets
of primes. Their product $d$ is at most $My$ because
\eqref{eq:tj} has just one extra prime. Since $y\le M$ we have $d\le N$. The condition
$d\mid P$ therefore costs at most $2N\rho_b(d)/d$ points. The resulting
sum factors over the groups.

Fix $\kappa_0=3/2$. We have, uniformly in $j$,
\[
   \sum_{l:\ p\mid l\Rightarrow p\in\PP_j}
      \frac{d_4(l)\rho_b(l)\kappa_0^{\Omega(l)}}{l}
         \le\prod_{p\in\PP_j}(1+O_b(1/p))\le C_b.
\]
Here the local power series converge also at $p=2$.
Consequently the restriction in \eqref{eq:tj} saves a factor
$\kappa_0^{-k_j-1}$. By \eqref{eq:largesum} and
\eqref{eq:sj} the sum of the mean errors over these replacements
is at most
\[
          \sum_{j\ge0} (C'_b)^{j+1}\kappa_0^{-k_j-1}
                           \ll_b e^{-cU}
\]
for large $U$, since $2^{j/2}$ grows at least linearly in $j$.
The error $O_b(M^{-1/4})$ is admissible as well. This proves \eqref{eq:transfer}.
\end{proof}

\subsect{Completion of Theorem~\ref{th:profiles}}
Under (L) and \textup{(RH$_{\rm ang}$)} take
$M=c_2'\sqrt{\log N/\log\log N}$ as in
Section~\ref{sec:local}. The sum $\E_b(N,M)$ is exponentially
small in $M$, by \eqref{eq:extract}. In
\eqref{eq:transfer} use $\log M\gg\log\log N$, enlarging $y$
to include the primes of $b$ if needed. Dyadic summation gives
\eqref{eq:profilegrow}. The fixed-$y$ assertions were proved
in Sections~\ref{sec:local}--\ref{sec:qual}.

Under (W) and \textup{(RH$_{\rm ang}$)} take $M=N^{1/10}$.
By Cauchy--Schwarz, Lemma~\ref{lem:wide} and
$d_3(m)\ll_\eps m^\eps$ we get
$\E_b(N,M)\ll_{b,\eps}N^{-1/2+\eps}M^{1/2}$.
This power saving is absorbed by the second term of
\eqref{eq:transfer} upon decreasing $c$. The same dyadic
argument gives \eqref{eq:profilepower}.

The estimates leave open the basic question of proving
cancellation at $b=1$ without a ratios assumption. Condition
(D) isolates a sufficient comparison on a short segment of the
critical strip. Even there the reciprocal of $L_k$ occurs
inside the average, and individual bounds such as
\eqref{eq:invL} are far too large to give \eqref{eq:D}.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, drafting the manuscript, testing finite identities,
checking the references and conducting internal reviews.
These are proposed proofs. No part is claimed to have been
verified and understood by a human. The results in this paper
have not been formally verified in Lean.